\documentclass[11pt,reqno]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.13in,headheight=14pt]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{sea}{HTML}{126864}
\definecolor{ink}{HTML}{204E78}
\definecolor{ochre}{HTML}{984819}
\tikzset{
  diagram/.style={font=\small,line cap=round,line join=round,
    >={Stealth[length=2.1mm,width=1.5mm]}},
  guide/.style={draw=black!55,densely dashed,thin},
  vector/.style={->,line width=.85pt,shorten >=1.6pt,shorten <=1.4pt},
  site/.style={circle,fill=black,inner sep=1.55pt},
  tag/.style={fill=white,inner sep=1.5pt}}
\usepackage{hyperref}
\hypersetup{colorlinks,linkcolor=blue!45!black,citecolor=green!35!black,
 urlcolor=blue!55!black,pdfauthor={Yao Xu},
 pdftitle={The least volume of an orientable hyperbolic 3-manifold with three cusps},
 pdfsubject={Hyperbolic geometry and low-dimensional topology}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\PSL}{PSL}
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathcal N}
\newcommand{\vot}{v_{\mathrm{oct}}}
\newcommand{\vtet}{v_{\mathrm{tet}}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\archive}{\nolinkurl{10.5281/zenodo.25859634}}
\title[The three-cusp volume minimum]{The least volume of an orientable hyperbolic
  3-manifold with three cusps}
\author{Yao Xu}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}.
Paper and code, DOI \mbox{\archive}.}
\date{}

\begin{document}
\begin{abstract}
Among connected, complete, orientable hyperbolic $3$-manifolds
without boundary with exactly three cusps, the magic manifold is the
unique volume minimizer up to isometry. Its volume is approximately
$5.33349$. We prove that every other such manifold has volume at least
$5.334$.
Starting from the low-cusp classification of Gabai, Haraway, Meyerhoff,
Thurston and Yarmola, we show that any competing manifold below this threshold
must admit an ideal triangle realizing all three pairwise cusp minima.
The proof bounds the contributions of further cusp lifts to volume by
placing triples of points on flat tori. We then compare parabolic images
of the vertices. Forced coincidences determine all three translation
lattices and give a covering by the magic manifold. The finite inequalities
are verified by integer interval arithmetic.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}

We determine the minimum volume for three cusps in the orientable
case by showing that only the magic manifold lies below $5.334$.
We consider connected, complete hyperbolic $3$-manifolds of finite volume
without boundary, in curvature $-1$. Let $\NN$ be the complement of the
minimally twisted three-chain link, also called the \emph{magic manifold}.
Isometries may reverse orientation.

\begin{theorem}\label{thm:main}
Let $M$ be orientable with exactly three cusps. Then
\[
  \vol(\NN)<5.334,\qquad
  M\not\cong\NN\ \Longrightarrow\ \vol(M)\ge 5.334 .
\]
In particular $\NN$ uniquely minimizes volume up to isometry.
\end{theorem}

Thurston constructed the hyperbolic structure on $\NN$ using two ideal
triangular prisms and described its arithmetic holonomy
\cite[Example~6.8.2]{Thurston}. Theorem~\ref{thm:main} confirms the prediction
of Agol \cite[\S4]{Agol} for three cusps and settles Zhang's
Conjecture~1.1 \cite{Zhang}. The uniqueness statement answers the
three-cusp case of Problem~3.1(d) in the list of Baykur, Kirby and
Ruberman \cite{K3}. The rational cutoff separates $\NN$ from all
other examples but leaves the next volume undetermined.

\subsection{The volume problem}
Write $\vtet$ and $\vot$ for the volumes of the regular ideal tetrahedron
and octahedron, respectively. Adams \cite{Adams} proved the lower bound
$n\vtet$ for $n$ cusps, without an orientability hypothesis.
Kellerhals \cite[Corollary~4.1]{Kellerhals} recovers this bound in dimension three
via simplicial volume. For orientable manifolds, Cao and Meyerhoff
\cite{CM} identified the two one-cusped minimizers, the figure-eight knot
complement and its sister, both of volume $2\vtet$. Agol
\cite[Theorem~3.6]{Agol} proved that the minimum for two cusps is
$\vot$, attained precisely by the Whitehead link complement and the
$(-2,3,8)$-pretzel link complement. Yoshida \cite[Theorem~1.2]{Yoshida}
proved that the $8^4_2$ link complement uniquely attains the four-cusp
minimum $2\vot$. For three cusps, sufficiently long Dehn filling of
one cusp yields a two-cusped hyperbolic manifold of strictly smaller
volume \cite[Theorem~6.5.6]{Thurston}. Thus Agol's theorem already gives
$\vol(M)>\vot$.

Agol \cite[\S4]{Agol} proposes minimally twisted chain links for
small cusp counts and records Venzke's observation about cyclic covers
for larger cusp counts. Kaiser, Purcell and Rollins
\cite{KPR} study volumes of chain links in this context.
Kin and Rolfsen \cite[\S\S5.5--5.6]{KR} give a braid description
of the three-cusp candidate, and Masai and Matsuda
\cite[\S8.3]{MM} discuss it from the viewpoint of a fibration.

Zhang's work on sutured and pared guts \cite{ZhangThesis,Zhang}
gives a stronger bound on a subclass. If every class in
$H_2(\overline M,\partial\overline M)$ is libroid, where $\overline M$
is a compact truncation, then $\vol(M)\ge 3\vot/2$
\cite[Theorem~1.3]{Zhang}. Zhang also deduces the conjectured minimum
from a proposed minimization for acylindrical taut sutured manifolds
\cite[Conjecture~1.4 and Theorem~1.5]{Zhang}. This approach draws on
volume estimates for geodesic boundary, a subject developed by Kojima
and Miyamoto \cite{KM} and Miyamoto \cite{Miyamoto}. Landry and Tsang
\cite[Example~10.3]{LT} study the proposed sutured minimizer.
The proof below leaves the sutured minimization problem open.

In a preprint Wang \cite[Theorem~A and \S\S9--11]{Wang} obtains
the three-cusp minimum $\vot$ when both orientabilities are allowed.
The minimizer there is nonorientable and has one torus cusp and two
Klein bottle cusps. Adams and Sherman \cite[Theorem~5.1]{ASh} had
characterized this example by its ideal triangulation. Wang's Theorem~C
also gives $\vol(M)>5.7239$ if no two cusp sections together surject
onto $H_1(M;\mathbb F_2)$. We adapt the integration over a cusp
region in Wang's Lemma~4.1 to the unequal, possibly overlapping
decorations required here.

\subsection{The geometric input and the finite problem}
A maximal neighborhood of \emph{one} cusp can have much smaller volume
than the whole manifold. Our starting point is the classification by
Gabai, Haraway, Meyerhoff, N.~Thurston and Yarmola
\cite[Theorem~1.1, Table~1 and Remarks~1.1(i)]{GHMTY}.
For a three-cusped manifold other than $\NN$ it gives a lower bound
of $2.62$ for the volume of each cusp expanded separately.
The challenge is to use these three estimates together, since the
expanded cusps can overlap.

Schmalian \cite[Proposition~1.4]{Schmalian} gives an algorithm to list
finitely many candidates containing all minimizers at a fixed cusp
count. For a fixed ambient manifold, minimizing over link complements
gives the topological volume studied by Kegel, Ray, Spreer, Thompson
and Tillmann \cite{Kegel}. Other geometric volume inequalities, involving
the systole and inradius, are developed by Sabourau \cite{Sabourau}.

The census label \code{s776} identifies $\NN$ in
\cite{GHMTY}.\footnote{The computational notes
\href{https://github.com/SCOPE-Science/SCOPE2026/blob/e828b47faf433b99e730adfb39f5a2b85addbfbc/2026/09/14/011/RESULT.md}{SCOPE-20260914-011}
and
\href{https://github.com/originaxiom/origin-axiom/blob/c3d67ffead54e2401edf8b667f1787e1bcee3e9f/frontier/B142_klein4_and_magic_cartography/FINDINGS.md}{B142, part B.1}
record the same census identification and approximate volume
without proving minimality.} For other descriptions of the example see
Thompson \cite{Thompson} on triangulations and Chen \cite{Chen} on
its character variety. Beyond the cited classification, we need no
census or bound on the number of tetrahedra.

Our search starts with three real numbers, one for each pair of cusps.
Choose a section of area one at each cusp and take the shortest
distance between lifts for each pair of distinct cusps. If one
triangle of lifts realizes all three minima, the distances determine
the covolumes of the translation lattices in coordinates adapted to
that triangle. The difficulty is that the preferred lifts for
different pairs need not agree. Such an incompatibility produces
extra points on the cusp tori, where we can test the distances among
triples of points. Even when a triangle exists, the covolumes alone
leave the lattice shapes undetermined. To recover the shapes we
compare images of each vertex under parabolics fixing the other two.

The estimates in Sections~\ref{sec:volume}--\ref{sec:finite} force
two pairs of parabolic images to coincide, determining a common
lattice with a generator of squared modulus two. In
Section~\ref{sec:identify} this lattice gives the holonomy inclusion
that identifies the manifold.

\section{Horoball weights and volume}\label{sec:volume}

We turn the three individual cusp bounds into a lower bound for
the volume of the whole manifold. The correction terms in
Lemma~\ref{lem:loss} account for overlaps of cusp neighborhoods.
We bound them using flat tori in Section~\ref{sec:torus}.

Suppose that $M$ satisfies the hypotheses of Theorem~\ref{thm:main},
that $M\not\cong\NN$, and that $\vol(M)<5.334$.
Write $M=\HH^3/\Gamma$ with $\Gamma$ torsion-free in $\PSL_2(\CC)$,
and use upper half-space coordinates $(z,h)\in\CC\times(0,\infty)$.
The \emph{label} of a lift is its cusp downstairs.

For the area-one sections define the \emph{weight} of two different
lifts to be the exponential of the signed distance between the
horospheres on the line joining their centers. The distance is
negative for overlapping horoballs. If one lift is at infinity with
section at height one, then its stabilizer acts as a lattice of
translations of covolume one. A finite lift of weight $x$ from
infinity has Euclidean diameter $1/x$. Two finite horoballs based at
$z,z'$ of diameters $D,D'$ have mutual weight
\begin{equation}\label{eq:finite}
                 \frac{|z-z'|^2}{DD'} ,
\end{equation}
as follows by inverting about one of their centers.
Changing section areas from one to $u_i,u_j$ divides the weight by
$\sqrt{u_i u_j}$, including when $i=j$.

A pair orbit is a $\Gamma$-orbit of unordered pairs of different lifts.
For distinct labels $i,j$, putting a lift of $i$ at infinity identifies
pair orbits with orbits of centers of label $j$ modulo the translation
lattice of $i$. Only finitely many orbits have weight below a given
bound. To see this, uniformly shrink the horoballs to a disjoint
packing. The weight bound gives a positive lower bound on finite
diameters after shrinking, so \eqref{eq:finite} separates the centers
on the torus.
Write $a\le b\le c$ for the least weights for three pairs of distinct
labels, naming the cusps so that
\[
                       a=w_{ij},\quad b=w_{ik},\quad c=w_{jk}.
\]
Enumerate weights for each pair of labels in nondecreasing order with
one entry per orbit, allowing ties and assigning weight $+\infty$ to
missing entries. Figure~\ref{fig:horoballs} shows the configuration
we seek. At this stage the three minimizing pairs may require
different choices of lifts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,scale=.88]
  % The vertical section through the two finite centers.
  \fill[ink!8] (-2.45,4.7) rectangle (5.25,5.55);
  \draw[ink,semithick] (-2.45,4.7) -- (5.25,4.7)
    node[pos=.98,above left] {$h=1$};
  \node[ink] at (1.4,5.1) {cusp $k$};
  \draw[sea,fill=sea!10,semithick] (0,.84) circle[radius=.84];
  \draw[ochre,fill=ochre!10,semithick] (2.8,.875) circle[radius=.875];
  \draw[black!65] (-2.45,0) -- (5.25,0);
  \node[sea,left] at (-.93,.84) {cusp $j$};
  \node[ochre,right] at (3.77,.875) {cusp $i$};
  \foreach \x in {0,2.8}{
    \draw[guide,->] (\x,0) -- (\x,5.72);
    \node[above] at (\x,5.72) {$\infty$};
    \node[site] at (\x,0) {};
    \node[site] at (\x,4.7) {};
  }
  \node[below=2pt] at (0,0) {$z$};
  \node[below=2pt] at (2.8,0) {$z'$};
  \draw[guide] (0,0) arc[start angle=180,end angle=0,radius=1.4];
  \draw[line width=1.1pt] (0,1.68) node[site] {} -- (0,4.7)
    node[midway,left=4pt] {$\log c$};
  \draw[line width=1.1pt] (2.8,1.75) node[site] {} -- (2.8,4.7)
    node[midway,right=4pt] {$\log b$};
  % The intersections on the semicircle are determined by the diameters.
  \pgfmathsetmacro{\leftangle}{180-2*atan(1.68/2.8)}
  \pgfmathsetmacro{\rightangle}{2*atan(1.75/2.8)}
  \draw[line width=1.1pt] (1.4,0) ++(\leftangle:1.4) node[site] {}
    arc[start angle=\leftangle,end angle=\rightangle,radius=1.4] node[site] {};
  \node[above=2pt] at (1.4,1.4) {$\log a$};
\end{tikzpicture}
\caption{A vertical section of upper half-space when one ideal triangle
realizes the three minima. The two vertical sides share the vertex at
infinity. The solid portions between horoballs have hyperbolic lengths
$\log a,\log b,\log c$, and the dashed portions continue to the ideal
vertices.}
\label{fig:horoballs}
\end{figure}

\begin{lemma}\label{lem:self}
Put $S=5.24$. Two different lifts of any one cusp have weight greater
than $S$. At a cusp with squared shortest translation length $d$ in
area-one coordinates, any incident weight $x$ satisfies
\[
                     S/x^2\le d\le 2/\sqrt3 .
\]
In particular $a>2.13$.
\end{lemma}
\begin{proof}
By \cite[Theorem~1.1]{GHMTY}, either every cusp separately admits
an embedded horocusp of volume greater than $2.62$, or the manifold
is a Dehn filling of a member of the list in their Table~1. The only
listed manifold with at least three cusps is \code{s776}, the magic
manifold. Since any nonempty filling reduces the cusp count and
$M\not\cong\NN$, the first alternative holds.
A horocusp has volume half its section area,
and the least weight of a pair of its lifts equals the area at first
self-contact, by the scaling rule.

Translating a center of weight $x$ from infinity by a shortest nonzero
lattice vector gives a pair of the same label and weight $x^2d$.
For the other bound, complete a shortest vector to a basis and
reduce the second vector along the first. Its squared length lies
between $d$ and $d/4+1/d$, which gives $d\le 2/\sqrt3$ and hence
$x^2\ge S\sqrt3/2>2.13^2$.
\end{proof}

\begin{lemma}\label{lem:packing}
If $x_m$ is the $m$th weight of a fixed pair of distinct labels,
then $x_m^2\ge mS\sqrt3/2$.
\end{lemma}
\begin{proof}
The first $m$ orbits in the plane have separation at least
$\sqrt S/x_m$ by \eqref{eq:finite} and Lemma~\ref{lem:self}.
For completeness take the periodic Voronoi polygons of the centers.
Each contains a disk of radius $\rho=\sqrt S/(2x_m)$ about its site.
An $n$-gon has area at least $\rho^2 n\tan(\pi/n)$, by moving the
sides to tangency and applying convexity to the half-angles between
consecutive outward normals. On a sufficiently large torus quotient
the mean side count is at most six by Euler's formula, since every
vertex has valence at least three. As $n\tan(\pi/n)$ is decreasing
and convex for $n\ge3$, the mean area $1/m$ is at least
$2\sqrt3\rho^2$.
\end{proof}

\begin{lemma}[Volume loss]\label{lem:loss}
Define $F(t)=\pi(t-1-\log t)$ for $t>1$ and $F(t)=0$ for $0\le t\le1$.
For any section areas $0<u_i,u_j,u_k\le S$,
\begin{equation}\label{eq:volume}
 \vol(M)\ \ge\ \frac{u_i+u_j+u_k}{2}
    -\sum_{\{l,m\}}\ \sum_{x\text{ on }lm}
                       F\bigl(\sqrt{u_lu_m}/x\bigr),
\end{equation}
where the first sum is over the three unordered pairs of distinct
labels and the second over their pair orbits.
\end{lemma}
\begin{proof}
Following \cite[Lemma~4.1]{Wang}, assign each point to the horoball
of least signed distance in the new decoration. This works even in
overlaps, since at a fixed point only finitely many lifts can have
distance below any given bound, as one sees by shrinking to a packing.
Ties form a null set.

Fix a lift of $l$ at infinity, now with section of area $u_l$ at height
one. A finite horoball of label $m$ and original weight $x$ from this
lift has diameter $t=\sqrt{u_lu_m}/x$. At horizontal distance $r$ from
its center, the bisector condition for belonging to the region at
infinity is $h^2\ge t-r^2$. The squared lower height of this region is
therefore the supremum of $(t-r^2)_+$ over the finite balls, where
$s_+=\max(s,0)$. Integrating $2h^{-3}\,dh$ vertically gives the
reciprocal of that supremum. Its shortfall below one is bounded by the
sum of the individual shortfalls. A ball with $t>1$ accounts for at most
\[
       2\pi\int_0^{\sqrt{t-1}}\left(1-\frac1{t-r^2}\right)r\,dr
                   =F(t).
\]
Here we have integrated over a fundamental region of area $u_l$ and
unfolded the translates of the ball. Balls of label $l$ incur no loss
by Lemma~\ref{lem:self}. Each orbit for distinct labels contributes at
both ends. Summing and dividing by two gives \eqref{eq:volume}.
\end{proof}

The packing bound in Lemma~\ref{lem:packing} leaves only finitely
many nonzero losses in \eqref{eq:volume}. To control their size we
need better lower bounds on the weights just beyond the first orbit.

\section{Three centers on a cusp torus}\label{sec:torus}

The distances among three centers on the same flat torus cannot vary
independently. We derive a test for three proposed lower bounds and
use it first to bound the second and third orbit weights and then
to test whether the three minima can fail to lie on one triangle.

In area-one coordinates take a reduced lattice basis
\[
          e_1=(\sqrt d,0),\qquad e_2=(t\sqrt d,1/\sqrt d),
          \qquad 0\le t\le\tfrac12
\]
after a possible reflection. The second vector is at least as long
as the first, so $t^2\ge1-1/d^2$. The triangle with vertices
$0,e_1,e_2$ in Figure~\ref{fig:torus} has circumcenter $C$ at
\[
             \left(\frac{\sqrt d}{2},
                  \frac{1-d^2t(1-t)}{2\sqrt d}\right).
\]
Copies of that triangle and its half-turn tile the plane, so the
squared covering radius is at most
\begin{equation}\label{eq:radius}
 R(d,t)=\frac14\left(d+\frac{(1-d^2t(1-t))^2}{d}\right).
\end{equation}
Indeed, every point of the triangle lies within the circumradius of
some vertex, as follows by averaging squared distances with the
barycentric coordinates of the point. This bound decreases with $t$.
If an incident weight is at most $e$, put
\[
 R_e=\max_{d\in[S/e^2,\,2/\sqrt3]}\frac{d+1/d}{4}.
\]
Convexity puts the maximum at an endpoint. In particular
\begin{equation}\label{eq:coarse}
                            c\le abR_a
\end{equation}
by choosing centers for $a,b$ at $i$ and minimizing their distance
by translation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram]
  \begin{scope}[scale=3.45]
    \coordinate (O) at (0,0);
    \coordinate (E) at (1,0);
    \coordinate (F) at (.32,1);
    \coordinate (C) at (.5,.3912);
    \fill[ink!8] (O) -- (E) -- (F) -- cycle;
    \draw[black!55] (E) -- (1.32,1) -- (F);
    \draw[ink,semithick] (E) -- (F);
    \draw[ink,vector] (O) -- (E);
    \draw[ink,vector] (O) -- (F);
    \draw[sea,dashed] (C) circle[radius={sqrt(.25+.3912*.3912)}];
    \draw[sea,line width=.9pt] (C) -- (E);
    \node[site,fill=sea] at (C) {};
    \node[above=1pt,sea] at (C) {$C$};
    \node[site] at (O) {};
    \node[below left] at (O) {$0$};
    \node[below right] at (E) {$e_1$};
    \node[above left] at (F) {$e_2$};
    \node[site] at (1.32,1) {};
    \node[above] at (1.32,1) {$e_1+e_2$};
    \draw[guide] (F) -- (.32,0);
    \draw[guide] (1.32,1) -- (1.46,1) (E) -- (1.46,0);
    \draw[<->,black!75] (1.42,.01) -- (1.42,.99)
      node[midway,tag] {$1/\sqrt d$};
    \node[below=1pt] at (.5,-.29) {(a) Basis triangle};
  \end{scope}
  \begin{scope}[shift={(7.0,0)},scale=3.45]
    \draw[black!55] (0,0) -- (1,0) -- (1.32,1) -- (.32,1) -- cycle;
    \draw[guide] (.32,1) -- (.42,1.3125) (1.32,1) -- (1.42,1.3125);
    \coordinate (Z1) at (.31,.20);
    \coordinate (Z2) at (.69,.55);
    \coordinate (Z3) at (.54,.90);
    \coordinate (Z4) at (.63,1.20);
    \draw[ink,vector] (Z1) -- (Z2);
    \draw[ink,vector] (Z2) -- (Z3);
    \draw[ochre,vector] (Z3) -- (Z4);
    \draw[ochre,densely dashed,semithick] (.25,0) -- (Z1);
    \foreach \z in {Z1,Z2,Z3} \node[site] at (\z) {};
    \node[site,draw=ochre,fill=white] at (Z4) {};
    \node[right=2pt] at (Z1) {$z_1$};
    \node[right=2pt] at (Z2) {$z_2$};
    \node[left=1pt] at (Z3) {$z_3$};
    \node[right=2pt,ochre] at (Z4) {$z_1+e_2$};
    \node[below left] at (0,0) {$0$};
    \node[below right] at (1,0) {$e_1$};
    \node[above left] at (.32,1) {$e_2$};
    \node[below=1pt] at (.66,-.29) {(b) Cyclic differences};
  \end{scope}
\end{tikzpicture}
\caption{Two uses of the same fundamental parallelogram.
In (a) the radius $|C-e_1|$ of the dashed circle bounds the covering
radius. In (b) the last arrow ends at a translate of $z_1$.
The short dashed segment shows how that arrow returns to $z_1$ across
the identified edges.}
\label{fig:torus}
\end{figure}

\begin{lemma}[Three-point test]\label{lem:three}
Let $D_1,D_2,D_3$ be lower bounds on the three squared torus
distances of three points, indexed by cyclic differences. Define
\begin{align*}
 L_i&=\sqrt{d(D_i-d/4)_+},&
 H_i&=\min\{1/2,1-L_j-L_k\},\\
 J_i&=\sqrt{(D_i-H_i^2/d)_+/d}
\end{align*}
for $\{i,j,k\}=\{1,2,3\}$. Necessary conditions are
\begin{equation}\label{eq:test}
 L_i\le\tfrac12,\quad \sum L_i\le1,\quad
 \sum J_i\le1+t,\quad \max D_i\le R(d,t).
\end{equation}
\end{lemma}
\begin{proof}
Start with representatives of the three differences summing to zero.
Center first the vertical coordinate modulo the rows and then the
horizontal coordinate modulo the shortest vector, obtaining
$(X_i\sqrt d,Y_i/\sqrt d)$ with $|X_i|,|Y_i|\le1/2$. This can
change the sum by a lattice vector, as in Figure~\ref{fig:torus}(b).
Their vertical coefficients sum to an integer $m$ with $|m|\le1$,
and $\sum X_i\equiv mt\pmod1$. We claim that
\[
                    \sum|Y_i|\le1,\qquad \sum|X_i|\le1+t.
\]
The first sum is the sum of three distances on a circle of
circumference one. If the second sum exceeded $1+t$, every magnitude
would exceed $t$. With all signs the same the absolute signed sum
would belong to $(1+t,3/2]$. With mixed signs it would lie strictly
between $t$ and $1-t$, since the two like terms have combined
magnitude at most one and the third has magnitude at most $1/2$.
Both possibilities contradict the congruence.

Now $dX_i^2+Y_i^2/d\ge D_i$ holds for the chosen representatives,
whether or not they are shortest. Hence $|Y_i|\ge L_i$, so
$|Y_i|\le H_i$ and $|X_i|\ge J_i$. Apply the two sums and
\eqref{eq:radius}.
\end{proof}

We can apply the test without knowing the shear, since the lower bounds
on $t$ from reduction and $\sum J_i-1$ can be inserted directly
into the decreasing function $R(d,t)$. The choice of three distinct
orbits depends on which weight we want to bound.

\subsection{Further orbits}
At one end of an edge take two orbits for this edge with first
and second weights $x,y$ and one orbit for the other incident
minimum $z$. If the opposite minimum is $w$, the three squared
distances are bounded below by
\begin{equation}\label{eq:second}
                 S/(xy),\qquad w/(xz),\qquad w/(yz).
\end{equation}
These inequalities follow from \eqref{eq:finite} for every translate
of either center. Testing at both ends bounds the second weight from
below, since a failed test with an upper bound for $y$ excludes all
smaller values.

If the third weight is at most $Y$, taking the first three orbits
of the same label gives the bounds
\begin{equation}\label{eq:third}
                   S/(xY),\qquad S/(xY),\qquad S/Y^2.
\end{equation}
Each edge has an endpoint incident to the shortest edge $a$, so for
this test we can require $d\ge S/a^2$. When weights coincide, the
orbits selected by their positions in the list are still distinct.

\subsection{Failure to realize all three minima}\label{sec:miss}
Call a triangle of lifts a \emph{minimum triangle} if it uses all
three labels and realizes $a,b,c$ simultaneously. Suppose none exists.
At $k$ choose centers for $b,c$ and minimize their distance by
translation. Their mutual weight $a'$ is strictly greater than $a$,
and
\begin{equation}\label{eq:extra}
                         a_2\le a'\le bcR_b ,
\end{equation}
where subscript 2 denotes a second weight.
View this configuration from $i$ and add a center realizing $a$.
The two $j$-orbits have weights $a,a'$ and the $k$-orbit has weight
$b$. The three squared distances are at least
\begin{equation}\label{eq:miss}
                 S/(aa'),\qquad c_2/(ab),\qquad c/(a'b).
\end{equation}
The second weight $c_2$ enters \eqref{eq:miss} because any choice of
translates for the first $j$-orbit and the $k$-orbit must have weight
strictly above $c$. Equality would give a minimum triangle.
We apply the same test from $j$ and for each
choice of the opposite vertex, always using the smaller incident
weight for the covering-radius bound in \eqref{eq:extra}.

Thus the failure of the three minima to occur together imposes an
extra three-point test at each cusp. Section~\ref{sec:finite} combines
these tests with the volume estimate to exclude that possibility.

\section{Parabolic images at a minimum triangle}\label{sec:triangle}

A minimum triangle determines the covolumes of the three cusp
lattices. We show how pairing and two coincidences among parabolic
images determine their shapes as well. This is the rigidity needed
to identify the manifold. We work with lifts throughout, so the
projection of the triangle to the manifold need not be embedded.

\subsection{The three lattices}
Normalize the triangle in Figure~\ref{fig:horoballs} by sending
the vertices of labels $k,j,i$ to $\infty,0,1$, respectively, so
the opposite weights in this order are $a,b,c$. The cyclic changes
of coordinate $z\mapsto 1-1/z$ and $z\mapsto 1/(1-z)$ bring the
other two vertices in turn to infinity. Denote the three translation
lattices by $P,Q,R$, each expressed in the coordinates putting its
own vertex at infinity, and their covolumes by $A,B,C$, respectively.
When we work at any one vertex, we cycle the notation with it,
writing $u,v$ for the two \emph{weights} incident at infinity and
$w$ for the opposite weight.

\begin{lemma}\label{lem:paired}
We have $A=uv/w$. For $p\in P$ the pair $(0,1-p)$ has weight
$w|1-p|^2$. In particular $1\notin P$ and $|1-p|\ge1$.
If $p\ne0$ and this pair belongs to the orbit of $(0,1)$, then
$p=2$ and $2\in P\cap Q\cap R$.
\end{lemma}
\begin{proof}
The area-one section at infinity has height $\sqrt A$, so the finite
diameters are $\sqrt A/u,\sqrt A/v$. Apply \eqref{eq:finite}, first
to $0,1$ and then after translating the second center. Since the labels are
distinct, no translation takes 1 to 0, and minimality of $w$ gives
$|1-p|\ge1$.

Write the stabilizers at the vertices using the matrices
\begin{equation}\label{eq:matrices}
 T_p=\begin{pmatrix}1&p\\0&1\end{pmatrix},\qquad
 U_q=\begin{pmatrix}1&0\\q&1\end{pmatrix},\qquad
 V_r=\begin{pmatrix}1+r&-r\\r&1-r\end{pmatrix}
\end{equation}
for $p\in P$, $q\in Q$, $r\in R$. These formulas follow by conjugating
translations by the cyclic coordinate changes, allowing negation of
parameters. If the two pairs are equivalent, their labels force the
map to fix 0. Thus $U_q(1)=1-p$ for some $q\in Q$.
The composite $T_pU_q$ fixes 1 and has derivative $(1-p)^2$ there.
Since a cusp stabilizer consists of parabolics and the identity, this
derivative is one. As $p\ne0$, we get $p=2$ and $q=-2$, and the
identity $T_2U_{-2}=-V_2$ in determinant-one matrices gives $2\in R$.
\end{proof}

Call the triangle \emph{paired} when all three lattices contain 2.
In this case the two triangles with third points $1,-1$ have their
corresponding edges in the same orbits, by $T_{-2}$ and $U_{-2}$.
At each vertex let $E$ be any available lower bound for $w_2/w$.
Lemma~\ref{lem:paired} implies
\begin{equation}\label{eq:opposite}
                         |1-p|^2\ge E
\end{equation}
for all nonzero $p$ in the unpaired case, and for all nonreal $p$
even in the paired case. Furthermore, if $2\in P$ and $E>1$, the
triangle must be paired. Indeed $(0,-1)$ has weight $w$ and there
is only one orbit of that weight.

\subsection{When two centers must agree}
The triangle has three different labels, but the images of one
vertex under parabolics at the other two vertices all have the
same label. This lets us apply Lemma~\ref{lem:self} again.

\begin{lemma}\label{lem:images}
For nonzero $p\in P$, $q\in Q$, we have, for either sign,
\begin{equation}\label{eq:pairok}
 |2\pm pq|^2\ \ge\
 \max\left\{\frac{S}{A|q|^2},\frac{S}{B|p|^2}\right\}.
\end{equation}
For $s\in P$ and nonzero $q\in Q$, $r\in R$, either
\begin{equation}\label{eq:sep}
              |(1-s)qr+q-r|^2\ge S/A
\end{equation}
or the two centers $T_sU_q\infty$ and $V_r\infty$ coincide. In the
latter case
\begin{equation}\label{eq:coincidence}
      r=-q,\qquad s=1-2/q,\qquad -1-2/q\in P,\qquad 2\in P.
\end{equation}
\end{lemma}

\begin{proof}
A determinant-one matrix with lower-left entry $\gamma\ne0$ maps
the horoball above height $\sqrt A$ to one of diameter
$1/(\sqrt A|\gamma|^2)$. In particular $U_q$ and $V_r$ yield
centers $1/q,1+1/r$ with these diameters for $\gamma=q,r$.
If $U_q\infty$ and $T_pU_{-q}\infty$ agreed, we would have $pq=2$,
making $T_{-p}U_q$ of trace zero and of order two in the projective
group. The centers are therefore distinct, with mutual weight
$A|q|^2|2-pq|^2$ by \eqref{eq:finite}. Negating $p$ and interchanging
the roles of the two vertices gives \eqref{eq:pairok} by
Lemma~\ref{lem:self}.
Reversing the cyclic order changes the coordinates at infinity by
$z\mapsto1-z$ and only negates the translation parameters.

For the other comparison, subtracting $s+1/q$ from $1+1/r$ gives
$1-s+1/r-1/q$, so \eqref{eq:finite} gives \eqref{eq:sep} unless the
centers agree. If they agree, $(T_sU_q)^{-1}V_r$ fixes infinity,
so $V_r=T_sU_qT_h$ projectively for some $h\in P$.
The lower rows $(r,1-r)$ and $(q,1+qh)$ agree up to sign. Equal
signs would imply $s=1$, which is impossible. Opposite signs give
$r=-q$, $s=1-2/q$ and $h=-1-2/q$. Thus $s-h=2$, as shown in
Figure~\ref{fig:period}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,scale=3.15]
  \coordinate (A) at (.25,{-sqrt(7)/4});
  \coordinate (B) at (.75,{sqrt(7)/4});
  \coordinate (D) at (-1.25,{sqrt(7)/4});
  \draw[thin,black!55] (-1.52,0) -- (1.32,0);
  \draw[guide] (0,0) -- (A) (1,0) -- (B);
  \node[site] at (0,0) {};
  \node[site] at (1,0) {};
  \node[above left] at (0,0) {$0$};
  \node[below right] at (1,0) {$1$};
  \draw[ink,vector] (A) -- (B) node[pos=.69,right=2pt] {$s$};
  \draw[sea,vector] (A) -- (D) node[pos=.68,above right=1pt] {$h$};
  \draw[ochre,vector] (D) -- (B) node[midway,above=2pt] {$s-h=2$};
  \node[site] at (A) {};
  \node[site] at (B) {};
  \node[site] at (D) {};
  \node[below=2pt] at (A) {$1/q$};
  \node[above=2pt] at (B) {$1-1/q$};
  \node[above=2pt] at (D) {$-1-1/q$};
\end{tikzpicture}
\caption{A coincidence in the complex boundary plane. Translation by
$s$ takes $U_q\infty$ to $V_{-q}\infty$. Translating the same starting
point by $h$ instead puts it two units to the left, so the horizontal
arrow is a period of $P$.}
\label{fig:period}
\end{figure}

For the test at a vertex we use $s\in\{0,p,-p\}$ and all independent
signs of $q,r$. Thus the left sides in \eqref{eq:sep} range over
$|(1-s)qr\pm q\pm r|^2$. In the unpaired case at a vertex with $E>1$,
a coincidence would imply pairing. In the paired case a forced
coincidence gives an equality of vectors in two different lattices.

\subsection{Parameters for an unpaired triangle}\label{sec:unpaired}
Choose a shortest vector $p$ of $P$, and set $D=|p|^2=Ad$,
$x=|\Re p|$. Here $d$ is still the squared shortest length after
rescaling to area one. From both signs in \eqref{eq:opposite} we get
\begin{equation}\label{eq:realhi}
                         2x\le 1+D-E.
\end{equation}
For a lower bound, take the parallel rows of lattice points along
the primitive vector $p$. Their spacing is $H=A/\sqrt D$.
The point 1 has distance $Y=\sqrt{1-x^2/D}$ from the row through
zero. If $A\ge d$, then $H\ge1\ge Y$. A nearest point on the next
row toward 1 has squared distance from 1 at most $(H-Y)^2+D/4$.
Since it is nonzero, we must have
\begin{equation}\label{eq:row}
       H-Y\ge\sqrt{(E-D/4)_+}\qquad(A\ge d).
\end{equation}
In particular if $g=\sqrt{(E-D/4)_+}$, then $H\ge g$ and
$x^2\ge D(1-(H-g)^2)_+$ in this case.

Choose a shortest vector with nonnegative imaginary part at each
vertex. For given $d,x$ the vector then has real part $\pm x$ and
imaginary part $\sqrt{Ad-x^2}$. We need only four of the eight sign
patterns, since simultaneously conjugating and negating the generators
reverses all three real signs and preserves the tests. These parameters allow us to test
\eqref{eq:pairok} for every pair and \eqref{eq:sep} at vertices
with $E>1$.

\subsection{Parameters for a paired triangle}\label{sec:paired}
The real period 2 is primitive in $P$, since a shorter positive
real divisor would violate $|1-p|\ge1$. Complete 2 to a basis with a
vector $p$ of imaginary part $A/2$, adjusting by a real period so that
$x=|\Re p|\le1$. For $e=\min(u,v)$ the shortest length bound and
\eqref{eq:opposite} give
\begin{equation}\label{eq:paired}
        x^2+A^2/4\ge AS/e^2,\qquad (1-x)^2+A^2/4\ge E .
\end{equation}
We again use four sign patterns. For the test at infinity use
the corresponding positive-height basis vectors $q,r$ in $Q,R$.
For each we also test its translate by $-2$ for positive real part
or by $2$ for negative real part, taking either at zero. Each of the
resulting vectors still completes 2 to a basis.

We say a vertex has a \emph{match} if for one of these choices and
signs \eqref{eq:sep} fails. By Lemma~\ref{lem:images} the two
positive-height vectors chosen in the other two lattices then agree,
since the signed parameters must be negatives. Count this vertex
once even if several comparisons force coincidences.

\begin{proposition}\label{prop:rigid}
If a paired minimum triangle has matches at two distinct vertices,
then up to reflection all three lattices are
\[
            2\ZZ+\alpha\ZZ,\qquad \alpha=(-1+i\sqrt7)/2.
\]
\end{proposition}
\begin{proof}
A match identifies the two opposite lattices because 2 and the
common positive-height vector form a basis for both. Matches at
distinct vertices identify different pairs, so all three lattices
agree. Let $q$ be a common positive-height vector from one match
and let $y=\Im q$. All the positive-height basis vectors now have
imaginary part $y$.
The shift $s=1\pm2/q$ given by \eqref{eq:coincidence} has imaginary
part of absolute value $2y/|q|^2$. It was chosen from $0,p,-p$, so
this nonzero quantity must be $y$. Thus $|q|^2=2$. Both $s$ and $2-s$
are periods, so $1-2/q=1-\overline q$ is a period. Subtracting $q$
gives $1-2\Re q\in2\ZZ$. Since $|\Re q|<\sqrt2$, we obtain
$\Re q=\pm1/2$ and $y=\sqrt7/2$, as claimed.
\end{proof}

It remains to show that the small-volume hypothesis forces a minimum
triangle, pairing and two matches. Each failure leaves a distinct set
of inequalities to test.

\section{The finite exclusion}\label{sec:finite}

We use interval subdivision to show that every configuration below
the volume cutoff satisfies the hypotheses of
Proposition~\ref{prop:rigid}. This is where the three-point tests
of Section~\ref{sec:torus} and the parabolic comparisons of
Section~\ref{sec:triangle} enter the same argument.
Section~\ref{sec:replay} gives the arithmetic conventions and replay
instructions.

\begin{proposition}[Computer-assisted]\label{prop:exclusion}
Under the assumptions at the start of Section~\ref{sec:volume},
a minimum triangle exists. Every such triangle is paired and has
matches at two or more vertices.
\end{proposition}

\begin{proof}
We subdivide the range of the three pair minima $(a,b,c)$,
testing the volume first and then, if necessary, the configuration
of the lifts.

\smallskip
\noindent\emph{Volume.}
The routine \code{volume} takes the largest lower bound in
\eqref{eq:volume} from the following choices of $(u_i,u_j,u_k)$.
The first family is $(u,u,v)$ with $(10u,10v)$ among
\[
\begin{array}{rrrrrr}
 (42,42)&(40,40)&(35,51)&(39,46)&(33,52)&(37,48)\\
 (41,44)&(43,43)&(38,38)&(45,45)&(41,41)&(36,36).
\end{array}
\]
The second is $(S,v,v)$ for $10v=42,43,44,45$.
Each choice gives a valid bound, so the argument requires no
optimality of the areas.

For a given edge, let $l_1$ be the lower endpoint of the weight
interval. We use $l_1$ for every orbit and also the packing lower
bound $\sqrt{mS\sqrt3/2}$ for orbit $m\ge2$. Since the loss vanishes
from $m=7$ onward, only the first six orbits can contribute.
A second pass takes the maximum of the bounds already obtained
and the improved lower bounds $l_2$ for $m\ge2$ and $l_3$ for $m\ge3$.

To compute $l_2$, the routine \code{seconds} starts with
$\max(l_1,3.012)$ by Lemma~\ref{lem:packing} and raises this lower
bound only when a trial upper bound fails \eqref{eq:second}.
Likewise \code{thirds} starts from $l_2$ and uses \eqref{eq:third}
to compute $l_3$. Both routines apply Lemma~\ref{lem:three} on
intervals of $d$. The search cutoffs $S$ and $4.5$ limit the trials
without imposing upper bounds on the actual weights.

\smallskip
\noindent\emph{Initial box.}
When $b\ge S$, the program checks that using $(2.13,S,S)$ as lower
bounds on the three weights in the first pass already gives volume
at least $5.334$. Thus $a\le b<S$, and \eqref{eq:coarse} gives
$c\le S^2R_S<40$. It suffices to cover
\[
         [2.13,S]\times[2.13,S]\times[2.13,40],\qquad a\le b\le c.
\]
At each node the program tightens the endpoints by ordering and
discards empty boxes. It excludes any box violating
\eqref{eq:coarse} or giving a lower bound of at least $5.334$ in
either volume pass.

\smallskip
\noindent\emph{No minimum triangle.}
For each choice in Section~\ref{sec:miss}, \code{couldMiss} tests
\eqref{eq:extra}--\eqref{eq:miss} using the upper bound on $a'$ in
the denominators and the lower bound on $c_2$ in the numerator, with
the corresponding substitutions under permutations. If this
alternative remains possible we subdivide the outer box. Otherwise
we can use a minimum triangle for the two remaining tests.

\smallskip
\noindent\emph{Unpaired triangle.}
For each corner the routine \code{corners} encloses $A=uv/w$ and
takes $E$ equal to the lower bound for $w_2$ divided by an upper bound
for $w$, rounded down. It bounds $d$ below by
$S/\min(u,v)^2$ and above by $2/\sqrt3$. The routine \code{narrow}
subdivides each $d$ interval, using \code{realPart} to intersect the
bounds on $x$ from \eqref{eq:realhi} and, when $A\ge d$ throughout,
\eqref{eq:row}. It takes the interval hull of all surviving $d$
intervals. The routine \code{isolated} then subdivides in the three
squared lengths and the three absolute real parts. At each step it
recomputes the bounds on $x$ and encloses the generators as in
Section~\ref{sec:unpaired}. A sign choice is excluded if
\eqref{eq:pairok} fails for some pair or if \eqref{eq:sep} fails
at a vertex with $E>1$. The last exclusion is valid by
\eqref{eq:coincidence} and Lemma~\ref{lem:paired}.

\smallskip
\noindent\emph{Paired triangle with fewer than two matches.}
The routine \code{paired} obtains three intervals for the absolute
real parts from \eqref{eq:paired}, which \code{flexible} subdivides
while trying the signs and translated basis vectors of
Section~\ref{sec:paired}. A failure of \eqref{eq:pairok} excludes
that choice of signs for the whole box, whereas a failure of
\eqref{eq:sep} forces a match. Since a match requires equality of
the positive-height generators, disjoint complex rectangles for
those generators also exclude the sign choice. Otherwise we mark
the vertex. Two marked vertices rule out the present alternative.

\smallskip
\noindent\emph{Coverage.}
Every auxiliary test returns \emph{possible} whenever the remaining
uncertainty is too large to exclude its alternative. In particular
a match is counted only if an upper bound on the left side of
\eqref{eq:sep} is strictly below a lower bound on the right.
If any alternative survives, \code{check} bisects a longest outer
interval, including the midpoint in both children. An unresolved
box of maximum width at most $10^{-3}$ would cause an error.
The replay visits $5845$ outer boxes, counting internal nodes,
and terminates successfully with no unresolved box.
\end{proof}

Thus the volume and separation bounds together force the two
matches needed in Proposition~\ref{prop:rigid}. We can now pass from
the common lattice to the group of the manifold.

\section{Identification and the volume comparison}\label{sec:identify}

We show that the magic manifold covers $M$ and compare their
volumes to force the covering to have degree one. By
Propositions~\ref{prop:exclusion} and \ref{prop:rigid}, after a
possible reflection we may use the common lattice $2\ZZ+\alpha\ZZ$
in all three cyclic coordinates.

\begin{lemma}\label{lem:cover}
The magic manifold covers $M$.
\end{lemma}
\begin{proof}
After changing coordinate by $z\mapsto-z$, the holonomy generators
for $\NN$ given by Thurston \cite[Example~6.8.2]{Thurston} become
$T_{-\alpha},V_\alpha,U_\alpha$ in \eqref{eq:matrices}. They belong
to the three cusp stabilizers in $\Gamma$, so the holonomy group of
$\NN$ is a subgroup of $\Gamma$.
\end{proof}

The congruence description discussed by Agol and Stover
\cite[\S3.1]{AgolStover} gives another way to see the inclusion.
We work in $\PSL_2$ to specify the index used in the volume formula.
Put $G=\PSL_2(\ZZ[\alpha])$, $F=\PSL_2(\ZZ)$. The ideal $(\alpha)$
has norm two. Reduction of $G$ modulo this ideal surjects onto
$\PSL_2(\mathbb F_2)$ already on $F$, so its kernel has index six.
Thurston's three matrices reduce to the identity and the holonomy
group has index six in $G$ by \cite[Example~6.8.2]{Thurston}.
Thus it equals this kernel.

The ring $\ZZ[\alpha]$ is norm Euclidean since rounding first to a
nearest row and then to a nearest integer translate within the row
gives squared error at most $7/16+1/4<1$. Its only units are $\pm1$,
so row reduction generates $G$ by $F$ and $T_\alpha$. Moving all the
$F$-letters in a word to the right shows that the kernel above is
generated by the level-two kernel in $F$ and the $F$-conjugates of
$T_\alpha$. The level-two kernel is generated by $T_2,U_2$. In the
first column the upper entry is odd and the lower even. Subtracting
a nearest even multiple of the smaller entry in absolute value
strictly reduces the larger until the lower entry vanishes. The
remaining matrix is an even translation up to sign. Modulo this
kernel, every element of $F$ is one of the three cyclic coordinate
maps times a translation on the right, by the action on
$\mathbb P^1(\mathbb F_2)$. Conjugating $T_\alpha$ by the cyclic
maps gives elements of the three stabilizers. This proves the
inclusion using the full kernel.

\begin{lemma}\label{lem:magic}
The volume of $\NN$ is less than $5.334$.
\end{lemma}
\begin{proof}
By the index six and the covolume and character formulas in Milnor's
chapter of Thurston's notes \cite[Theorem~7.4.1 and pp.~168--169]{Milnor},
\begin{equation}\label{eq:series}
            \vol(\NN)=\frac{7\sqrt7}{4}
                         \sum_{n\ge1}\frac{\chi(n)}{n^2},
\end{equation}
where $\chi$ is the quadratic character modulo seven. Its positive
residues are $1,2,4$ and its negative residues are $3,5,6$. After
$700$ terms the partial sums of the remaining characters lie between
zero and two, so summation by parts bounds the tail above by
$2/701^2$.

Let $B=10^{10}$, $u(n)=\lceil B/n^2\rceil$ and
$v(n)=\lfloor B/n^2\rfloor$. For $1\le n\le700$ let $P$ be the sum of
$u(n)$ over the positive residues and $N$ the sum of $v(n)$ over
the negative ones. The integer comparisons verified in
\code{MagicVolume.upper} give
\[
  2645752^2>7\cdot10^{12},\qquad
  \frac{7\cdot2645752}{4\cdot10^6}\,
  \frac{P+2u(701)-N}{B}<\frac{5334}{1000}.
\]
This bounds \eqref{eq:series} as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Under the contrary assumptions of Section~\ref{sec:volume},
Lemma~\ref{lem:self} allows three disjoint open horocusps of area
$2.13$ simultaneously. Thus $\vol(M)\ge3\cdot2.13/2=3.195$.
The covering of Lemma~\ref{lem:cover} has finite degree since
$\NN$ has finite volume, and degree at least two would imply
$\vol(M)<5.334/2=2.667$ by Lemma~\ref{lem:magic}. Hence the degree
is one, contradicting $M\not\cong\NN$. Since Lemma~\ref{lem:magic}
places $\NN$ itself below the cutoff, it is the unique minimizer.
\end{proof}

\section{Computer-assisted parts and replay}\label{sec:replay}

We explain why rounding and subdivision preserve the bounds in
Proposition~\ref{prop:exclusion} and how to reproduce both computations.
The C++ program covers the continuous domain in that proposition,
while Lean verifies the final integer inequalities in
Lemma~\ref{lem:magic}. The proofs above supply the geometric
reduction, the justification of the bounds and the analytic estimate
for the series tail.

\subsection{Integer enclosures}
The interval unit is $1/U$ with $U=10^6$. In \code{bounds.h}, the
functions \code{mul}, \code{sq}, \code{divlo} and \code{root}
round down on nonnegative arguments. Their capitalized counterparts
\code{Mul}, \code{Sq}, \code{Div} and \code{Root} round up.
For input integer $n$, the floating-point square root proposes an
integer $m$, and the program requires
$m^2\le nU<(m+1)^2$ by integer arithmetic before using $m,m+1$.
For signed interval products \code{complex.h} takes the minimum
and maximum of the four endpoint products and allows for truncation
toward zero by subtracting or adding $U-1$ before division by $U$.
Complex multiplication uses these rectangles, and summing the
upward-rounded squares of the two maximum absolute coordinates
bounds the squared norm from above. Products have explicit operand checks
and the replay enables traps for signed overflow.

Since $F$ is nondecreasing, it suffices to bound it above at an upper
endpoint $v>1$. With $z=(v-1)/(v+1)$ the subtracted logarithm is
bounded below by
\[
                    \log v\ge 2\sum_{j=0}^8\frac{z^{2j+1}}{2j+1}.
\]
We round every term down and bound the multiplier $\pi$ above
by $355/113$. To see the latter bound, use Machin's identity
$\pi/4=4\arctan(1/5)-\arctan(1/239)$, bounding the first arctangent
by its alternating expansion through degree nine and the second
through degree three. The resulting upper bound is less than $355/452$.

\subsection{Subdivision details}
All endpoints are included. For a $d$ interval $[d_-,d_+]$ the
routine \code{possible} uses
\[
 \sqrt{d_-(D_i-d_+/4)_+},\qquad
 \sqrt{(D_i-H_i^2/d_-)_+/d_+}
\]
as lower bounds for $L_i,J_i$, respectively, using lower $D_i$ and
upper $H_i$. It tests the covering radius first at the shear lower
bound from $d_-$ and then also with the lower bound from
\eqref{eq:test}. In \eqref{eq:radius} it uses $d_+$ in the first
term, $d_-$ in the fraction, and the lower shear bound. For the
coarser radius the endpoint $d=2/\sqrt3$ contributes
$7/(8\sqrt3)<0.505183$. The compile-time comparisons in
\code{check.cpp} verify this rounding and those used for the packing
and length constants.

In units of $1/U$, for maximum outer width $b_0$ the auxiliary
precision is $\delta=\max(250,\lfloor b_0/4\rfloor)$.
The tests for triples and the preliminary subdivision of shortest
lengths stop at width $\delta$ if still possible. The searches for
second and third weights keep only certified lower bounds, stopping
when the trial interval has width at most $\delta$.
For unpaired triangles \code{isolated} bisects a largest coordinate
width, counting the widths of $d$ twice, until the maximum is at
most $4\delta$ or the box is excluded. For paired triangles
\code{flexible} uses the same stopping rule on the three real parts.
If $\delta>10000$ or $\delta>15000$, respectively, the program may
defer the corresponding inner search by returning \emph{possible}.
Consequently an early stop at any inner level cannot by itself
discard an outer box.

\subsection{Replay}
The archive contains the seven source and toolchain files, a
script and a guide in \code{code/}. With Bash, a C++17 compiler
supporting \code{-ftrapv} and Lean~4.34.1 installed, run the following
commands in the unpacked archive.
\begin{verbatim}
cd code
./verify.sh all --controls
\end{verbatim}
The script uses \code{clang++} by default and requires exit status
zero for each positive check. The interval computation reports
$5845$ outer boxes, and Lean reports that \code{MagicVolume.upper}
depends on no axioms. The script also requires both deliberately
altered copies to fail with the expected diagnostics.
\begin{itemize}
\item \code{symmetric} restricts all three weights to
$[2.645751,2.645752]$, which contains $\sqrt7$, and permits three
matches in \code{flexible}. The resulting box is unresolved.
\item \code{too-small} substitutes $5333$ for $5334$ in the
cross-multiplied integer comparison. The Lean kernel rejects it.
\end{itemize}
For just the positive checks use \code{./verify.sh}. Together the
two checks reproduce the finite exclusion and the arithmetic
comparison using only the supplied sources and the listed software.

\section*{AI declaration}
The author chose the problem, set the target and the verification
standards, and directed the work. AI systems were used extensively
in developing the proof and code, searching the literature, reviewing
the argument independently and drafting the paper. The computations
can be replayed as described in Section~\ref{sec:replay}. The author
takes full responsibility for the content of this paper.

\end{document}